\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,tikz,fancyhdr,microtype}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{14324B}
\definecolor{blue}{HTML}{065F70}
\definecolor{rust}{HTML}{9C3E20}
\definecolor{linegray}{HTML}{B2C7CE}
\definecolor{tint}{HTML}{EFF6F6}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Saman Farhat},pdftitle={Different orientations with the same quasisymmetric B-function},
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height .5pt\hfill}}
\newtheoremstyle{result}{8pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{main}{Theorem}

\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\B}{\mathcal B}
\newcommand{\op}{^{\mathrm{op}}}
\newcommand{\bb}[1]{\mathbf{#1}}
\newcommand{\indic}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\NN}{\mathbb P}
\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\tight}{\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}}
\newcommand{\deschead}[1]{\par\smallskip\noindent\textbf{\color{blue}#1.}\enspace}
\tikzset{ar/.style={-{Stealth[length=2.2mm]},line width=.85pt,draw=ink},
spec/.style={-{Stealth[length=2.4mm]},line width=1.3pt,draw=rust},
roundnode/.style={circle,draw=blue,fill=white,inner sep=1pt,minimum size=7.6mm},
panel/.style={draw=linegray,fill=tint,rounded corners=3pt}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Different orientations with the same quasisymmetric B-function}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Different orientations with the same quasisymmetric B-function},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Different orientations with the same quasisymmetric \texorpdfstring{\emph{B}}{B}-function}{Saman Farhat}

\tight
\begin{abstract}\noindent
The quasisymmetric $B$-function counts vertex colorings by the
multiplicity of each color and the numbers of arcs along which the
color increases or decreases. For every $n\ge42$ we construct a simple
graph on $n$ vertices with vertex connectivity $n-19$. The graph is
rigid, meaning that its only automorphism is the identity. We fix the
directions of all but $\lfloor n/21\rfloor$ edges. All
$2^{\lfloor n/21\rfloor}$ ways to orient the remaining edges give
acyclic orientations with the same function, pairwise nonisomorphic
even up to reversal. We also construct a rigid bipartite graph on
42 vertices whose two alternating orientations, obtained by directing
all edges from one side to the other, have the same function. Equality
holds even with separate color counts at sources and sinks and extends
to rigid bipartite graphs of unbounded vertex connectivity.
\end{abstract}
\sect{Two reconstruction questions}
Take a connected bipartite graph with at least one edge and direct
all edges from one side to the other. With just the colors 1 and 2, there is exactly one coloring
in which the color increases along every arc. It puts 1 on the first
side and 2 on the second. If the sides have different sizes, the number
of vertices colored 1 in this single coloring tells us which way the
edges point. Suppose the sides have the same size and no symmetry of the graph
interchanges them. Can we recover the direction if we count \emph{all} colorings?

Let $D=(V,A)$ be a finite digraph and write $uv$ for the arc $u\to v$.
Color the vertices with positive integers from $\NN=\{1,2,\ldots\}$,
giving a vertex of color $c$ the variable $x_c$. Along an arc an
increase in color (an \emph{ascent}) contributes $y$, a decrease
(a \emph{descent}) contributes $z$, and a tie contributes one. With
$\bb x=(x_1,x_2,\ldots)$ and all variables commuting, the
quasisymmetric $B$-function of Awan and Bernardi~\cite[\S8.1]{AB} is
\begin{equation}\label{eq:B}
 \B_D(\bb x;y,z)=
 \sum_{f:V\to\NN}\prod_{v\in V}x_{f(v)}
 \prod_{uv\in A} K(f(u),f(v)),\qquad
 K(c,d)=\begin{cases}
 y&c<d,\\ 1&c=d,\\ z&c>d .
 \end{cases}
\end{equation}
It is \emph{quasisymmetric} in $\bb x$ because an increasing relabeling
of the colors used preserves every comparison. It suffices to prove identities on each
finite palette $[q]=\{1,\ldots,q\}$ with independent color variables,
since every monomial uses only finitely many colors. Setting $x_i=1$
for $i\le q$ and $x_i=0$ otherwise gives the ordinary $B$-polynomial
$B_D(q;y,z)$.

Write $D\op$ for the result of reversing every arc. Then
$\B_{D\op}(\bb x;y,z)=\B_D(\bb x;z,y)$. For the ordinary polynomial,
replacing each color $c$ by $q+1-c$ shows that reversal always preserves
$B_D(q;y,z)$. In the full series this substitution also reverses the color
multiplicities. For instance, in the opening example with side sizes
$a,b$ and $m$ edges, the coefficient of $y^m$ on $[2]$ changes from
$x_1^a x_2^b$ to $x_1^b x_2^a$.

A vertex is a \emph{source} if no arc enters it and a \emph{sink} if
no arc leaves it. An orientation is \emph{alternating} if every vertex
is a source or a sink. On a connected bipartite graph with an edge,
choosing one source forces the roles along every path, so the two
alternating orientations are precisely the ones just considered.
Awan and Bernardi ask whether $\B$ distinguishes alternating digraphs
up to isomorphism and whether it distinguishes the nonisomorphic
orientations of any fixed graph~\cite[Questions~10.6(iv) and~10.7(i)]{AB}.

We give a common counterexample. A graph is \emph{rigid} if its only
automorphism is the identity. On such a graph different orientations
are necessarily nonisomorphic. We write $\kappa$ for the vertex
connectivity of the underlying graph, the minimum number of vertices
whose deletion disconnects it or leaves just one vertex. The underlying
graphs in both theorems are simple. In the first we may even use
two variables per color, one counting sources and one counting sinks.
\begin{main}\label{th:alt}
A rigid bipartite graph on 42 vertices with 95 edges and $\kappa=2$
has two alternating orientations with the same $\B$. For each $t\ge1$
this also holds on a rigid bipartite graph with $42+2t$ vertices,
$96+40t+t^2$ edges and $\kappa=t+3$. In both cases equality holds
with separate color variables for sources and sinks.
\end{main}
A digraph is \emph{self-reverse} if it is isomorphic to its reverse.
Reversal interchanges $y,z$, so self-reversal implies symmetry in
these variables. Theorem~\ref{th:alt} disproves the converse in
Sawant's Conjecture~19~\cite{S} (see also Section~\ref{sec:questions}).
If we agree to identify reverses, the two orientations
in Theorem~\ref{th:alt} count as one. How many different orientations
can still have the same series?

Call an orientation \emph{acyclic} if it has no directed cycle.
A \emph{completion} of a partially oriented graph assigns a direction
to each unoriented edge.
\begin{main}\label{th:many}
For every $n\ge42$ there is a rigid graph on $n$ vertices with
$\kappa=n-19$ in which all but $r=\lfloor n/21\rfloor$ edges can be
oriented so that every one of the $2^r$ completions is acyclic and has
the same $\B$. No two completions are isomorphic, even up to reversal.
\end{main}
At $n=42$ this gives four orientations on a graph of connectivity 23,
different from the bipartite graph of Theorem~\ref{th:alt}. In general,
the number of choices grows exponentially while $n-\kappa$ stays
constant. Sawant proved that $\B$ determines every orientation
of a path up to isomorphism~\cite[Corollary~14]{S}. Our examples
do not settle the tree cases of~\cite[Questions~10.6(i)--(iii)
and~10.7(ii)]{AB}.

There is an undirected precedent for the role of connectivity.
Tutte~\cite[\S\S3--4]{Tutte} joined two graphs along a set of vertices
in different ways to preserve the Tutte polynomial, an invariant
defined recursively by edge deletion and contraction. Brylawski adapted
this construction to obtain nonisomorphic graphs of arbitrarily high
connectivity with the same \emph{polychromate}, which counts vertex
partitions by block sizes and the number of edges internal to the
blocks~\cite[Definition~4.1, Theorem~4.6 and Corollary~4.7]{Bry}.

Here the underlying graph is fixed. We must preserve the two directed
comparison counts for each choice of color multiplicities. Both proofs
start with the same graph and two distinguished vertices, called
terminals. We can exchange their prescribed colors by a permutation
that depends on the coloring, although no automorphism exchanges
the terminals. Joining two copies of the graph gives the alternating
pair. Joining the terminals themselves gives an edge whose direction
we can choose freely.
\sect{Four roots and two terminals}\label{sec:frame}
A transposition exchanges two vertices. A permutation is even or odd
according as it is a product of an even or an odd number of transpositions.
We shall arrange that exchanging the terminals would force an odd
permutation of four vertices on which only even permutations are allowed.

Begin with an alternating digraph $R$, which we call the \emph{frame}.
Of its seven sources, four are the \emph{roots} $U_0,U_1,U_2,U_3$.
The other three, $C_0,C_1,C_2$, correspond to the three ways of dividing
the four indices into disjoint pairs. Writing $ij$ for the unordered pair
$\{i,j\}$, we denote these perfect matchings by
\[
 M_0=\{01,23\},\qquad M_1=\{02,13\},\qquad M_2=\{03,12\}.
\]
For each $p=ij\in M_k$ add two sinks $X_p,Y_p$. We specify a sink $v$
by its parents, the vertices in $N^-(v)$ that send an arc to $v$.
Read the subscripts of $C$ modulo three. We take
\begin{equation}\label{eq:parents}
 N^-(X_p)=\{U_i,U_j,C_k\},\qquad
 N^-(Y_p)=\{U_i,U_j,C_k,C_{k+1}\}.
\end{equation}
Thus $X_p$ identifies the matching of $p$, and the extra parent of $Y_p$
identifies the next matching in cyclic order. The six pairs give twelve
sinks and $6(3+4)=42$ arcs on 19 vertices. To form $T$, add two sinks,
the \emph{terminals} $a,b$, with $N^-(a)=\{U_1,U_3\}$ and
$N^-(b)=\{U_2,U_3\}$. Now there are 21 vertices and 46 arcs.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[panel] (0,0) rectangle (7,3.54);
\draw[panel] (7.38,0) rectangle (14.38,3.54);
\node[font=\sffamily\small\bfseries,text=blue] at (3.5,3.14) {One pair $ij\in M_k$};
\node[font=\sffamily\small\bfseries,text=blue] at (10.88,3.14) {Four additional arcs};
\foreach \p/\label/\x in {i/U_i/0.85,j/U_j/2.55,k/C_k/4.35,l/{C_{k+1}}/6.1}{
 \node[roundnode] (\p) at (\x,2.28) {$\label$};}
\node[roundnode] (X) at (2.12,.65) {$X_p$};
\node[roundnode] (Y) at (4.85,.65) {$Y_p$};
\foreach \p in {i,j,k}{
\draw[ar] (\p)--(X);\draw[ar] (\p)--(Y);}
\draw[spec] (l)--(Y);
\foreach \i/\x in {0/8.24,1/9.93,3/11.73,2/13.53}{
\node[roundnode] (u\i) at (\x,2.28) {$U_{\i}$};}
\node[roundnode] (a) at (10.53,.65) {$a$};
\node[roundnode] (b) at (12.98,.65) {$b$};
\draw[ar] (u1)--(a);\draw[ar](u3)--(a);
\draw[ar] (u2)--(b);\draw[ar](u3)--(b);
\end{tikzpicture}\par
\small\emph{Left.} The arc from $C_{k+1}$ to $Y_p$ records the successor of $M_k$.\\
\emph{Right.} The four roots meet neither terminal, just $a$, both, or just $b$, in that order.
\end{center}

Write $\aut(R)$ for the automorphism group of $R$ and $A_4$ for the
group of even permutations of the four root indices.
\begin{lem}\label{lem:rigid}
Restriction to the roots identifies $\aut(R)$ with $A_4$.
The underlying graph of $T$ is rigid and remains connected after
deleting any one vertex.
\end{lem}
\begin{proof}
In $R$ every source has degree six, whereas $X_p$ and $Y_p$ have degrees
three and four. We can therefore distinguish sources, $X$ vertices and $Y$ vertices
even after forgetting the directions. Among the sources a root has three
$X$ neighbors and a $C$ vertex has two.

Let $\sigma$ permute the roots and let $\rho$ be its induced permutation
of the matchings. An extension must take $X_p$ to $X_{\sigma(p)}$,
so it must take $C_k$ to $C_{\rho(k)}$. The corresponding requirement
at $Y_p$ is precisely $\rho(k+1)=\rho(k)+1$ modulo three. Conversely,
when this holds, \eqref{eq:parents} gives a unique extension.
The permutations $\rho$ preserving this cyclic order are the three even
permutations of the matchings. Each transposition of roots fixes one
matching and interchanges the other two. Thus $\sigma$ and $\rho$ have
the same sign, proving the first assertion.

In $T$ only the terminals have degree two, so every automorphism of the
underlying graph restricts to one of $R$. Interchanging $a,b$ would force
the odd permutation $(1\ 2)$, since $U_0$ meets neither terminal and
$U_3$ meets both. Fixing $a,b$ individually fixes all four roots and
hence the whole graph.

On the roots and the $X$ vertices we have the complete graph $K_4$
with one vertex inserted in each edge. Deleting a root leaves a
subdivided triangle with three leaves, and deleting an $X$ leaves a
subdivision of $K_4$ minus an edge. In either case the remaining
vertices of this subgraph stay connected. After any single deletion,
each surviving $C$ still meets an $X$, and every remaining $Y$ or
terminal still meets a root.
\end{proof}

\sect{Exchanging colors without exchanging vertices}\label{sec:swap}
The transposition $(1\ 2)$ interchanges the terminal neighborhoods
but cannot extend to $R$. We shall compose it with a second odd
permutation chosen after seeing the root colors.

Let $Q$ be a finite palette and $M$ a matrix indexed by $Q$ over a
commutative ring. Give an arc from color $c$ to color $d$ the factor
$M(c,d)$. A vertex of color $c$ in $T$ contributes $u_c$ at a source
and $v_c$ at a sink. With all variables commuting, let $F_M(s,t)$
be the sum of these products over colorings with $f(a)=s$, $f(b)=t$,
including the terminal weights $v_s v_t$.

If two colors give the same factor on arcs into $b$, we may substitute
one for the other as far as $b$ is concerned. We use this freedom for
one set of colors at $b$ and the complementary set at $a$.
\begin{lem}\label{lem:swap}
Suppose $L\subseteq Q$ is such that $M(c,t)$ is constant for $c\in L$ and
$M(c,s)$ is constant for $c\notin L$. Then $F_M(s,t)=F_M(t,s)$.
There is a bijection preserving the color multiset on each side and
the multiset of arc factors.
\end{lem}
\begin{proof}
For $s=t$ take the identity. Suppose $s\ne t$. Record the position
of a root by two bits, indicating adjacency to $a$ and to $b$ in that
order. The entries in the square are root indices.
\[
\begin{array}{c|cc}
 & a\text{-bit }0 & a\text{-bit }1\\ \hline
 b\text{-bit }0 & 0 & 1\\
 b\text{-bit }1 & 2 & 3
\end{array}
\]
Call a color \emph{low} if it belongs to $L$ and \emph{high} otherwise.
We shall move low colors within columns and high colors within rows.
Let $I$ be the set of positions occupied by low colors, with complement
$I^c$ in $\{0,1,2,3\}$. Use the first applicable row of the table,
taking the first eligible pair in that row.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Move $\tau$\\ \midrule
$I$ contains $\{0,2\}$ or $\{1,3\}$ & Transpose that pair.\\
$I^c$ contains $\{0,1\}$ or $\{2,3\}$ & Transpose that pair.\\
$I=\{0,3\}$ & Use $(0\ 2\ 3\ 1)$.\\
$I=\{1,2\}$ & Use $(0\ 1\ 3\ 2)$.\\
\bottomrule
\end{tabular}
\end{center}
If neither transposition is available, each column contains at most one
low color and each row at most one high color. There must be two of
each, with the low colors on a diagonal. For $I=\{0,3\}$ the low colors
move $0\to2$ and $3\to1$, while the high colors move $2\to3$ and
$1\to0$. The other cycle reverses these moves. In particular every
choice of $\tau$ is odd and respects the required rows and columns.

At $a$ the low colors contributing a factor are unchanged as a multiset.
There are two arcs into $a$, so the number of high colors contributing
there is also unchanged. All their factors are equal by hypothesis.
At $b$ the same argument applies with low and high interchanged.
Thus $\tau$ preserves the arc factors at both terminals. Moreover,
we can recover the move from the resulting tuple. A transposition
leaves $I$ unchanged, while the two cycles exchange the diagonals and
are inverses.

Now let $\pi=(1\ 2)$. On the square, $\pi$ interchanges the two bits.
If we also exchange $s,t$, each terminal factor moves with its terminal
color. On the frame itself we apply only the composite $\pi\tau$,
with $\tau$ first. This permutation is even, so Lemma~\ref{lem:rigid}
extends it uniquely to an automorphism of $R$. Moving the colors along
this automorphism preserves all internal arc factors and the color
multiset on each side.

To invert the map, undo $\pi$ on a \emph{copy} of the output root
tuple. The table applied to this copy gives $\tau^{-1}$. On the
untouched output frame apply the extension of $\tau^{-1}\pi$ once,
and exchange the terminal colors back.
\end{proof}

For $K$ in~\eqref{eq:B} and $s<t$, take $L=\{c:c\le s\}$. Then
$K(c,t)=y$ on $L$ (including $c=s$) and $K(c,s)=z$ off $L$
(including $c=t$). Transposing $K$ interchanges $y,z$, so the same
choice works for $K^{\mathsf T}$. For $s>t$ invert the map for $(t,s)$.

\sect{Opposite orientations of a rigid graph}\label{sec:paired}
We use the terminal symmetry twice, once on $T$ and once on its
reverse. For an alternating orientation $D$ without isolated vertices,
write $\B_D^{\rm sep}(\bb u,\bb v;y,z)$ for~\eqref{eq:B} with the
factor $x_c$ replaced by $u_c$ at a source and by $v_c$ at a sink.
These variables follow the roles in the orientation under consideration.
An old sink of color $c$ contributes $u_c$ after reversal.

Let $T'$ be a disjoint copy of $T$, with terminals $a',b'$. Reverse
its arcs, so that $a',b'$ become sources, and join it to $T$ by three arcs.
\[
 H=(T')\op\sqcup T\ \ +\ \ \{a'\to a,\ b'\to b,\ b'\to a\}.
\]
This orientation is alternating, with 21 sources, 21 sinks and
$2\cdot46+3=95$ arcs. Reverse all arcs and interchange the copies.
The two horizontal arcs return to their original positions. Only the
diagonal changes.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\k in {0/0,7.65/1}{
\begin{scope}[xshift=\x cm]
\draw[panel] (0,0) rectangle (2.24,2.38);
\draw[panel] (4.38,0) rectangle (6.62,2.38);
\node at (.74,1.19){$(T')\op$};\node at (5.99,1.19){$T$};
\node[roundnode](x) at (1.71,1.76){$a'$};
\node[roundnode](y) at (1.71,.62){$b'$};
\node[roundnode](a) at (4.91,1.76){$a$};
\node[roundnode](b) at (4.91,.62){$b$};
\draw[ar](x)--(a);\draw[ar](y)--(b);
\ifnum\k=0
\draw[spec](y)--(a);
\node[font=\small,text=blue] at (3.31,-.42){$H$};
\else
\draw[spec](x)--(b);
\node[font=\small,text=blue] at (3.31,-.42){$H\op$ after interchanging copies};
\fi
\end{scope}}
\end{tikzpicture}
\end{center}

\deschead{Equality of the series}
Work on $[q]$. Let $F(i,j)$ be the sum on $T$ with colors $i,j$ at
$a,b$, and $G(k,l)$ the sum on $(T')\op$ with colors $k,l$ at $a',b'$.
Lemma~\ref{lem:swap} gives $F(i,j)=F(j,i)$. To compute $G$ on a copy
of $T$, transpose $K$ and interchange $\bb u,\bb v$. The same lemma
then gives $G(k,l)=G(l,k)$. Multiplying by the factors of the three
joining arcs and summing gives the series for $H$ on $[q]$,
\begin{equation}\label{eq:join}
 \sum_{i,j,k,l\in[q]} F(i,j)G(k,l)K(k,i)K(l,j)K(l,i).
\end{equation}
For $H\op$ in the right-hand picture, $K(k,j)$ replaces $K(l,i)$.
Now interchange $i,j$ and simultaneously $k,l$ in~\eqref{eq:join}.
The two horizontal factors trade places, the two sums $F,G$ are
unchanged, and the diagonal factor becomes $K(k,j)$. Since $q$ was
arbitrary, we have proved
\[
 \B_H^{\rm sep}(\bb u,\bb v;y,z)=\B_{H\op}^{\rm sep}(\bb u,\bb v;y,z).
\]
Setting $\bb u=\bb v=\bb x$ gives
$\B_H(\bb x;y,z)=\B_H(\bb x;z,y)$.

\deschead{Nonisomorphism and rigidity}
The joining edges are precisely those with both endpoints of degree
at most four. Every edge inside a copy of $T$ meets a vertex of
degree at least six. Deleting the three joins recovers the two
connected halves. In the displayed coordinates a directed isomorphism
must preserve the half sending the arcs and the half receiving them.
Lemma~\ref{lem:rigid} then fixes the correspondence within each half,
which is incompatible with the change of diagonal.

The same argument fixes every directed automorphism of $H$ pointwise.
In a connected bipartite graph the side of one vertex determines all
the others. Thus an automorphism of the underlying graph either
preserves both sides, giving an automorphism of $H$, or exchanges them,
giving an isomorphism $H\simeq H\op$. The second case is impossible.

\deschead{Connectivity}
After any one deletion both halves remain connected by
Lemma~\ref{lem:rigid}, and at least one of the disjoint edges $a'a,b'b$
survives. Deleting $a,b$ separates the halves. Hence $\kappa(H)=2$,
as asserted in the first part of Theorem~\ref{th:alt}.

\deschead{Order polynomials}
Declare $u<v$ when $u\to v$. There is no directed path of length two,
so this defines a partially ordered set, or \emph{poset}, whose longest
chains have two elements. The posets for $H$ and $H\op$ are
nonisomorphic and dual, meaning that all comparisons are reversed.
Their common weak order enumerator counts colorings with $f(u)\le f(v)$
for $u<v$, retaining the color monomial. It is obtained at $(y,z)=(1,0)$.
For the strict order enumerator take the coefficient of $y^{95}z^0$,
requiring all 95 arcs to be ascents.

Setting the first $q$ color variables to one and the rest to zero
gives the corresponding order polynomials. For every dual pair the
color change $c\mapsto q+1-c$ proves equality of these polynomials.
Our bijection also preserves each color multiplicity on each side.

\sect{Arbitrarily high vertex connectivity}\label{sec:high}
If a new source sends an arc to every old sink, the product of the
new factors depends only on its color and the old sink color
multiplicities. The two lists of variables let us add many such
vertices. We distinguish them by omitting the edges of a path.

\begin{proof}[Completion of the proof of Theorem~\ref{th:alt}]
Fix $t\ge1$. Add sources $p_1,\ldots,p_t$ and sinks $q_1,\ldots,q_t$
to $H$. Direct an arc from each $p_i$ to every old sink and from every
old source to each $q_j$. Include $p_i\to q_j$ unless
\begin{equation}\label{eq:path}
 |i-j|=1\qquad\text{or}\qquad i=j=1 .
\end{equation}
Write $H_t$ for the resulting orientation. The omitted pairs form a path
through all $2t$ new vertices. From the middle edge $p_1q_1$ follow
either arm by increasing the index and changing sides at each step.
For $t=1$ the path consists of the middle edge alone. Counting the
$2t-1$ omissions gives
\[
 |V(H_t)|=42+2t,\qquad
 |A(H_t)|=95+42t+t^2-(2t-1)=96+40t+t^2.
\]

\begin{center}
\begin{tikzpicture}[x=1.29cm,y=1cm]
\foreach \x/\lab in {0/q_5,1/p_4,2/q_3,3/p_2,4/q_1,5/p_1,6/q_2,7/p_3,8/q_4,9/p_5}{
\node[roundnode] (v\x) at (\x,0) {$\lab$};}
\foreach \x/\j in {0/1,1/2,2/3,3/4,5/6,6/7,7/8,8/9}
{\draw[draw=ink,line width=.9pt] (v\x)--(v\j);}
\draw[draw=rust,line width=1.35pt](v4)--(v5);
\end{tikzpicture}\par
\small The omitted edges for $t=5$. Reflecting the path interchanges the two sides.
\end{center}

\deschead{Color sums}
In $H_t\op$ interchange the names $p_i,q_i$ for each $i$.
Condition~\eqref{eq:path} is symmetric in $i,j$, so the new vertices
induce the same oriented graph as before. Fix their colors, say
$\alpha_i$ at $p_i$ and $\beta_j$ at $q_j$. Absorb the factors of all
arcs between old and new vertices into the weights of the old vertices.
A source and a sink of color $c$ now have respective weights
\[
 u'_c=u_c\prod_{j=1}^t K(c,\beta_j),
 \qquad
 v'_c=v_c\prod_{i=1}^t K(\alpha_i,c).
\]
The factors on the new vertices alone agree. Substitute $\bb u',\bb v'$
into the identity of Section~\ref{sec:paired} and sum over $\alpha,\beta$.
This proves equality for $H_t$ and $H_t\op$ with separate variables.

\deschead{Rigidity}
An old vertex has degree at most $t+8$ and a new one has degree at
least $21+t-2=t+19$. Any automorphism preserves the old graph, hence
fixes it pointwise and preserves both sides. Among the new vertices
it must preserve the path of omitted pairs. The only nonidentity
symmetry of a path is reflection, which here exchanges the sides.

\deschead{The exact cut}
The minimum degree is $t+3$, attained at an old $X$ vertex. Deleting
its neighbors isolates it. For the reverse bound, delete at most $t+2$
vertices. Any two new vertices on the same side had at least
$21+t-4$ common neighbors, as each missed at most two vertices on the
opposite side. Since $21+t-4>t+2$, the surviving new vertices on
each side lie in one component.

If no new vertex survives, at most $(t+2)-2t=2-t\le1$ old vertices
were deleted. The old graph remains connected since $\kappa(H)=2$.

If new vertices survive on just one side, they meet every surviving
old vertex on the opposite side. Each old vertex on their own side still has a neighbor by the
minimum degree bound, so it too belongs to this component.

Suppose new vertices survive on both sides. Every surviving old
vertex meets the opposite new side. Thus a single surviving edge between
new vertices suffices to connect the whole graph.
If there is no such edge, at most two new vertices survive on each
side by~\eqref{eq:path}. At most $(t+2)-(2t-4)=6-t\le5$ old vertices
were then deleted. They met at most $5\cdot8<95$ old edges, so an
old edge survives and joins the two sides. This proves
$\kappa(H_t)=t+3$.
\end{proof}
\sect{Reversing one arc}\label{sec:one}
To obtain two orientations that remain distinct up to reversal, return
to a single copy of $T$ and add an edge between its terminals. Write
\[
 D_+=T+(a\to b),\qquad D_-=T+(b\to a).
\]
The new arc compares the two terminal colors directly. We shall see
that it suffices to exchange them when the two directions give different
factors.

For a finite palette $Q$ and a matrix $M$ as in Section~\ref{sec:swap},
give a vertex of color $c$ the same weight $x_c$ wherever it occurs.
With $\bb x=(x_c:c\in Q)$ a list of commuting variables, the resulting
sum on $D=(V,A)$ is
\begin{equation}\label{eq:gen}
 Z_D(M,\bb x)=\sum_{f:V\to Q}\prod_{v\in V}x_{f(v)}
        \prod_{uv\in A} M(f(u),f(v)).
\end{equation}
In particular $Z_D(K,\bb x)$ on $[q]$ is the restriction of $\B_D$
to those colors. We also allow a partially ordered palette $Q$, with
weak and strict comparisons denoted by $\le_Q$ and $<_Q$.
Write $\indic{P}$ for one if the condition $P$ holds and zero otherwise.
The next two tests assign a factor $w$ for a successful comparison
and one for a failed one.
\begin{prop}\label{prop:one}
The two orientations $D_+,D_-$ of a rigid graph with 21 vertices and
47 edges are acyclic and nonisomorphic even up to reversal.
They have the same $\B$. They also have equal $Z$ for either of the
following matrices on any finite poset $Q$, with $w$ an indeterminate.
\begin{equation}\label{eq:poset}
 M(c,d)=w^{\indic{c\le_Q d}}\qquad\text{or}\qquad
 M(c,d)=w^{\indic{c<_Q d}}.
\end{equation}
\end{prop}
\begin{proof}
The added edge $ab$ is the only edge whose endpoints both have degree
at most four. Hence any automorphism preserves it and restricts after
its deletion to an automorphism of the rigid graph underlying $T$.
Rigidity now rules out an isomorphism between the two orientations.
A directed path using the new arc ends at its head and can have at
most one preceding arc. All other directed paths have length at most
one. Both orientations are acyclic, each with seven sources, thirteen
sinks and one vertex of positive indegree and outdegree. Reversal
interchanges the source and sink counts, ruling out an isomorphism
to the reverse.

Set $\bb u=\bb v=\bb x$ in $F_M$. Grouping colorings by the colors
$s,t$ at $a,b$ gives
\begin{equation}\label{eq:skew}
 Z_{D_+}(M,\bb x)-Z_{D_-}(M,\bb x)=
 \sum_{s,t\in Q} F_M(s,t)\bigl(M(s,t)-M(t,s)\bigr).
\end{equation}
For $M=K$, Lemma~\ref{lem:swap} pairs the summands for $(s,t)$ and
$(t,s)$ with opposite signs. For either matrix in~\eqref{eq:poset},
equal or incomparable colors give zero in the parentheses. It remains
to pair the terms for $s<_Q t$ with their reverses. Take
$L=\{c:c\le_Q s\}$ for the weak test and $L=\{c:c<_Q s\}$ for the
strict one. Transitivity gives $M(c,t)=w$ on $L$, and the definition
of $L$ gives $M(c,s)=1$ off $L$. The lemma applies again. We have used
no symmetry of $F_M$ at incomparable colors.
\end{proof}

\deschead{Why three colors never suffice}
For $|Q|\le3$ the two sums agree for every matrix $M$. Two roots must
have the same color. Take the first such
pair in lexicographic order of its indices. Its transposition $\tau$
fixes the root color tuple and so preserves all terminal factors.
As in Lemma~\ref{lem:swap}, extend the even permutation $(1\ 2)\tau$
to $R$ and exchange the terminal colors. Undoing $(1\ 2)$ on a copy
of the output tuple recovers the original tuple, hence the chosen
pair. This gives the required bijection. Section~\ref{sec:examples}
gives a matrix on four colors that separates the two orientations.

\deschead{What reachability loses}
In the \emph{reachability poset} of an acyclic digraph we put $u<v$
when a directed path of positive length leads from $u$ to $v$.
In either $D_+$ or $D_-$, the only arc whose endpoints are also
joined by a longer directed path goes from $U_3$ to the head of the
new arc. Indeed $U_3$ is the only common parent of $a,b$ in $T$.

In $D_+$ the sets of root indices below the tail and head of the new
arc are $\{1,3\}$ and $\{1,2,3\}$, respectively. In $D_-$ they are
$\{2,3\}$ and $\{1,2,3\}$. The even permutation $(1\ 3\ 2)$ takes the
first pair of sets to the second. Extend it to $R$ and exchange $a,b$.
This preserves every comparison, since we have accounted for all comparisons involving the terminals.
The reachability posets are therefore isomorphic. In
Section~\ref{sec:paired} reachability records exactly the arcs, so
the two alternating orientations have nonisomorphic posets.
\sect{Independent edge reversals in a dense graph}\label{sec:power}
For each edge whose direction we want to choose, take a copy of the
21-vertex graph in Proposition~\ref{prop:one}. If we joined every two copies by all
possible edges, permuting the copies would preserve the underlying
graph. We need to omit enough edges to recover the order of the copies
without spoiling the equality of the color sums.

\deschead{Three sets of color variables}
Partition the vertices of $T$ into the roots, the vertices recording
the matchings, and the remaining vertices, including both terminals.
\[
 \mathcal U=\{U_0,U_1,U_2,U_3\},\qquad
 \mathcal C=\{C_0,C_1,C_2\},\qquad
 \mathcal L=V(T)\setminus(\mathcal U\cup\mathcal C).
\]
The automorphism of $R$ in Lemma~\ref{lem:swap} permutes
$\mathcal U$ and $\mathcal C$ separately, and the terminal exchange
stays within $\mathcal L$. The bijection thus preserves the color
multiset in each set. For incomparable terminal colors
in~\eqref{eq:poset}, the two directions of $ab$ have the same weight
for each coloring. Hence Proposition~\ref{prop:one} still holds if
we give each set its own list of color variables in~\eqref{eq:gen}.

\begin{proof}[Proof of Theorem~\ref{th:many}, construction and equality]
Write $n=21r+s$, with $r\ge2$ and $0\le s<21$. Form $r$ disjoint blocks
$P_1,\ldots,P_r$, choosing a copy of $D_+$ or $D_-$ independently
for each. Use $\mathcal U_i,\mathcal C_i,\mathcal L_i$ for the three
sets in $P_i$. Order the parts as $P_1,\ldots,P_r$ followed by $s$
single vertices $p_1,\ldots,p_s$. Put in every arc from an earlier
part to a later one with the following exceptions.
\begin{itemize}\setlength{\itemsep}{1pt}
 \item Omit all arcs from $\mathcal C_i$ to $\mathcal U_{i+1}$ for $1\le i<r$.
 \item If $s>0$, omit all arcs from $\mathcal C_r$ to $p_1$ and the arcs
 $p_j\to p_{j+1}$ for $1\le j<s$.
\end{itemize}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\i in {0/1,4.0/2,8.0/3}{
\begin{scope}[xshift=\x cm]
\draw[panel] (0,0) rectangle (2.86,2.52);
\node[text=blue] at (1.43,2.17){$P_{\i}$};
\node at (.5,1.63){$\mathcal U_{\i}$};
\node at (2.36,1.63){$\mathcal C_{\i}$};
\node[text=ink] at (1.43,.78){$\mathcal L_{\i}$};
\foreach \j in {0,...,3}{\fill[blue] (.48,.23+.35*\j) circle (2.15pt);}
\foreach \j in {0,...,2}{\fill[rust] (2.38,.29+.462*\j) circle (2.15pt);}
\end{scope}}
\foreach \x in {0,4}{\foreach \a in {0,...,2}{\foreach \b in {0,...,3}{
\draw[draw=ink,line width=.42pt,shorten <=2.5pt,shorten >=2.5pt]
(\x+2.38,.29+.462*\a)--(\x+4.48,.23+.35*\b);}}}
\foreach \j in {1,2,3}{
\node[roundnode,minimum size=6.5mm](p\j) at (10.91+1.08*\j,.75){$p_{\j}$};}
\foreach \a in {0,...,2}{\draw[draw=ink,line width=.55pt,shorten <=2.5pt](10.38,.29+.462*\a)--(p1);}
\draw[draw=ink,line width=.55pt] (p1)--(p2) (p2)--(p3);
\end{tikzpicture}\par\nobreak
\small Missing edges for $r=s=3$. Each group of crossing lines joins
$\mathcal C_i$ to $\mathcal U_{i+1}$.
\end{center}

Order each block so that all its arcs point forward. Concatenating
these orders and appending $p_1,\ldots,p_s$ proves acyclicity.
Write $G_n$ for the common underlying graph.

Each block lacks
$\binom{21}2-47=163$ edges, and each consecutive pair of blocks lacks
$3\cdot4=12$ edges between them. For $s>0$ there are $3+(s-1)$
further omissions. Hence
\[
 |E(G_n)|=\binom n2-163r-12(r-1)-\begin{cases}
 0 & s=0,\\ s+2 & s>0.
 \end{cases}
\]
For instance, $n=154$ gives seven blocks and seven extra vertices,
with $10\,559$ edges and $128$ choices of orientation.

Fix the colors outside one block $P_i$. For any one of its three sets
$S$, each outside vertex sends arcs to all of $S$, receives arcs from
all of $S$, or has no neighbor in $S$. Denote the first two sets of
outside vertices by $I_S$ and $O_S$, respectively. A vertex of color
$d$ in $S$ contributes, together with its arcs to the outside, the weight
\[
 x^S_d=x_d\prod_{v\in I_S}M(f(v),d)
              \prod_{v\in O_S}M(d,f(v)).
\]
These are precisely three substitutions, one for each list of variables.
All factors wholly outside $P_i$ are fixed. The equality with three lists
therefore allows us to reverse $ab$ in $P_i$ for each fixed outside
coloring. Sum over those colorings, then change one block at a time.
This proves equality for $K$ on every $[q]$, hence for $\B$, as well as
for both matrices in~\eqref{eq:poset}.
\end{proof}

\sect{Rigidity and the minimum cuts}\label{sec:cut}
We recover the ordered blocks from the missing edges and then use
the same edges to find every minimum vertex cut, a smallest set of
vertices whose removal disconnects $G_n$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:many}]
Let $F=\overline{G_n}$ be the complement, in which two distinct
vertices are adjacent precisely when they are nonadjacent in $G_n$.
In $F$ every $p_j$ has degree at most four. A block vertex has at
least $20-8=12$ neighbors in its own block in $F$, since its degree
within the block in $G_n$ is at most eight. Thus the extra vertices
can be recognized and set aside.

\deschead{Recovering the blocks}
On the remaining vertices form an auxiliary graph, joining two vertices
when they have at least eight common neighbors in the remaining part
of $F$. To see why eight suffices, consider vertices in consecutive
blocks $P_i,P_{i+1}$. Their common neighbors in $F$ can only belong
to $\mathcal C_i\cup\mathcal U_{i+1}$, a set of size seven. For blocks
two steps apart, a common neighbor would have to belong to both
$\mathcal U_{i+1}$ and $\mathcal C_{i+1}$ in the intervening block.
These sets are disjoint. Blocks farther apart have no common neighbor
either.

Within a block take a vertex of internal degree three in $G_n$, say
$X_{01}$. For any other vertex in the block, at least $21-2-3-8=8$
of the remaining vertices are adjacent to neither in $G_n$. Hence
$X_{01}$ is adjacent to every other vertex of its block in the auxiliary
graph. Its connected components are exactly the blocks.

Two blocks have an edge of $F$ between them precisely when they are
consecutive. This recovers a path of blocks. On each step three vertices
of one block and four of the other meet the edges of $F$ between them.
Reading from three to four recovers the order $P_1,\ldots,P_r$.
Each block is now fixed pointwise by Proposition~\ref{prop:one}.
If $s>0$, only $p_1$ among the extra vertices meets a block in $F$.
Fixing this end of the path fixes every $p_j$. Thus $G_n$ is rigid.
All $2^r$ choices are consequently nonisomorphic. They agree on every
edge between $P_1$ and $P_2$, so none can be isomorphic to the reverse
of another.

\deschead{A single block}
First consider deletions inside a block of $G_n$. After deleting at
most two vertices, at least two roots remain. For any surviving pair
of roots, one of their common neighbors $X_p,Y_p$ connects them unless
both were deleted. In that case all roots survive and a route through
a third root connects the pair.

Each surviving $C$ vertex originally had four $Y$ neighbors. If at
most one root was deleted, some such $Y$ survives with a root parent.
If two roots were deleted, all four $Y$ vertices survive and at most
one has lost both roots. Thus all surviving $C$ vertices are connected
to the roots. Each remaining $X_p$ or $Y_p$ either meets a root or
has lost both roots, in which case its $C$ parent survives. Finally,
if a terminal lost both parents, the other terminal survives with a
root parent and the edge $ab$ connects them. The block stays connected.

\deschead{Size of a disconnected set}
A vertex set induces a disconnected subgraph of $G_n$ exactly when it
can be partitioned into nonempty sets $A,B$ with all cross pairs edges
of $F$. We bound $|A|+|B|$ and determine when it reaches 19.

If an extra vertex survives, name the sides so that $p_j\in A$
for some $j$. Then $|B|\le4$. If $B$ also
contains an extra vertex, then $|A|\le4$. Otherwise $B$ consists of block
vertices adjacent in $F$ to $p_j$, so $j=1$ and $B\subseteq\mathcal C_r$.
In this case $|B|\le3$. A member of $\mathcal C_r$ has just $14+1=15$
neighbors in $F$, so $|A|\le15$. In either case at most 18 vertices
remain. The same bound holds within a single block by the two-deletion
argument above.

We are left with sets meeting at least two blocks and no extra vertices.
Two vertices from blocks at distance at least two are adjacent in $G_n$.
They must lie on the same side of the partition, so any vertex on the
other side would be a common neighbor in $F$. We have seen that there
is none. Thus only two consecutive blocks $P_i,P_{i+1}$ occur.

If both $A$ and $B$ meet both blocks, each vertex must have a neighbor
in $F$ across the two blocks. All lie in $\mathcal C_i\cup\mathcal U_{i+1}$,
giving at most seven. Otherwise interchange $A,B$ if necessary so that
$A$ lies in one block. As $B$ meets the other block, either
$A\subseteq\mathcal C_i$ on the left or $A\subseteq\mathcal U_{i+1}$
on the right. In either case no two vertices of $A$ are adjacent in $G_n$.
Pick any vertex of $A$. In $G_n$ it has at least six neighbors in
its own block. All lie outside $A$ by independence and outside $B$ by
separation.
At most 15 vertices of that block remain. In the other block at most
four remain if it is on the right and at most three if it is on the left.

\deschead{Equality and the cuts}
To reach $15+4=19$, we must have $A\subseteq\mathcal C_i$ on the left
and omit exactly six vertices there. Each member of $A$ must have
these six as its internal neighbors in $G_n$. Different $C$ vertices
have different $X$ neighbors by~\eqref{eq:parents}, so $A=\{c\}$
is a singleton. Conversely, each $c\in\mathcal C_i$ with $i<r$ has
$14+4=18$ neighbors in $F$. Retaining $c$ and all 18 isolates $c$
in $G_n$, attaining the bound.

The largest disconnected induced subgraph has 19 vertices, so
$\kappa(G_n)=n-19$. The minimum cuts are precisely the open neighborhoods
$N_{G_n}(c)$, the sets of vertices adjacent to $c$ in $G_n$, for
$c\in\mathcal C_i$ and $i<r$. Within one block these sets differ on
the $X$ vertices. Across blocks the chosen vertices are adjacent in
$G_n$, so each belongs to the other's neighborhood and not to its own.
There are exactly $3(r-1)$ minimum cuts.
\end{proof}
\sect{What the examples distinguish}\label{sec:questions}
\deschead{Reconstruction up to reversal}
Sawant asks whether the full function distinguishes acyclic digraphs
and, separately, whether the ordinary $B$-polynomial does so when
reverses are identified~\cite[Questions~4 and~18]{S}.
Proposition~\ref{prop:one} gives a negative answer to both questions.
Indeed, equality of $\B$ implies equality of the ordinary polynomials
at every positive integer $q$, hence as polynomials in $q$. Theorem~\ref{th:alt}
alone would leave the second question unanswered, since the alternating
orientations are reverses. Both main theorems give pairs without a
directed $2$-cycle, that is, without a pair of opposite arcs, as
requested in~\cite[Question~20(b)]{S}.

\deschead{What follows from an earlier example}
Sawant~\cite[Fig.~8]{S} gives two nonisomorphic digraphs $X,Y$ on
eight vertices with equal $\B$, each containing exactly one pair of
opposite arcs. In the thesis~\cite[Chapter~6, Figs.~6.2--6.3]{Thesis},
Sawant proves equality by comparing the digraphs obtained by deleting
the opposite arcs and those obtained by contracting their endpoints
with the vertex weights combined. We first show how much follows from this pair
alone.

For any disjoint digraphs $X,Y$, their \emph{directed join}
$X\triangleright Y$ is their union with all arcs from $X$ to $Y$ added.
Narayanan and Sawant treat joins with a single vertex in their withdrawn
preprint~\cite[\S5]{NS}. For the general formula, work on $[q]$ and let
$\alpha=(\alpha_1,\ldots,\alpha_q)$ record the numbers of vertices
of each color in $X$. Write $b_X(\alpha)$ for the coefficient of
$\bb x^\alpha=\prod_i x_i^{\alpha_i}$ in $\B_X$, and similarly for
$Y$ and $\beta$. Exactly $\alpha_i\beta_j$ new arcs go from color $i$
to color $j$, whence
\[
 \B_{X\triangleright Y}=
 \sum_{\alpha,\beta} b_X(\alpha)b_Y(\beta)\bb x^{\alpha+\beta}
             \prod_{i,j=1}^q K(i,j)^{\alpha_i\beta_j}.
\]
Thus either factor may be replaced by any digraph with the same series.

Apply this formula to Sawant's pair. Since $\B_X=\B_Y$, the reversal
identity also gives $\B_{X\op}=\B_{Y\op}$. Taking $Z=X\triangleright Y\op$
and replacing both factors gives
\[
 \B_Z=\B_{Y\triangleright X\op}=\B_{Z\op}.
\]
Let $d$ be the common number of vertices of $X,Y$. In either join every
vertex of the first factor has at least $d$ outgoing arcs. A vertex of
the second has at most $d-1$, since these digraphs have no loops or
repeated arcs. Thus an isomorphism $Z\simeq Z\op$ would restrict to an
isomorphism $X\simeq Y$. This disproves the converse in
Sawant's Conjecture~19~\cite{S}. The join still contains opposite arcs.
Theorem~\ref{th:alt} gives the same failure of the converse for alternating
orientations of a rigid simple bipartite graph.

Repeatedly adjoining a universal sink, a new vertex receiving one arc
from every old vertex, gives the infinitely many pairs sought
in~\cite[Question~20(a)]{S}. Each step preserves equality by the join
formula and creates no directed cycle. Since the new sink is unique,
deleting it recovers the preceding digraph and proves nonisomorphism
by induction. Starting instead from Proposition~\ref{prop:one}, we can
arrange that only one arc changes direction and exclude every longer
directed cycle.
\begin{cor}\label{cor:digon}
There are infinitely many pairs of connected nonisomorphic digraphs with
equal $\B$ that differ by reversing one arc and have exactly one directed
cycle, of length two.
\end{cor}
\begin{proof}
To each of $D_+,D_-$ add vertices $p,d$, the arcs $p\to d$, $d\to p$,
$p\to a$, $p\to b$, and $m\ge0$ additional leaves with arcs to $p$.
For fixed colors $s,t$ at $a,b$ and color $c$ at $p$, the only new
factors involving $s,t$ have product $K(c,s)K(c,t)$. This is symmetric
in $s,t$, even before summing over the new colors. Hence the cancellation
in~\eqref{eq:skew} still applies.

The enlarged digraph is connected, and no arc leads back from the old
vertices to the new ones. The only directed cycle is therefore the pair
of opposite arcs between $p,d$. Deleting its two vertices leaves $m$
isolated vertices and a single nontrivial component, $D_+$ or $D_-$.
An isomorphism would contradict Proposition~\ref{prop:one}. Varying $m$
gives infinitely many pairs.
\end{proof}

\deschead{Self-reverse digraphs}
Question~7.1 of the withdrawn preprint~\cite{NS} asks whether $\B$
distinguishes digraphs within the class of self-reverse digraphs.
Take $D_+\triangleright D_+\op$ and $D_-\triangleright D_-\op$.
Exchanging the copies identifies each join with its reverse. The join
formula gives equality of the series, and the outdegree threshold
$d=21$ again recovers the first factor. By Proposition~\ref{prop:one}
the joins are nonisomorphic. They are acyclic orientations of the same
simple graph, since all arcs between copies point from the first to
the second.

\sect{Two separating tests}\label{sec:examples}
A partial order on the colors suffices to separate $H$ from $H\op$.
For $D_+$ and $D_-$, Proposition~\ref{prop:one} already allows partial
orders, so we change the weight of a successful comparison.

For a finite poset $Q$, let $S_D(Q)$ count colorings satisfying
$f(u)\nleq_Q f(v)$ on every arc $uv$. Thus a descent or a pair of
incomparable colors is allowed, and a tie is forbidden. For the second
test let $[c,d]_Q=\{e\in Q:c\le_Q e\le_Q d\}$, which is empty if
$c\nleq_Q d$. Let $I_D(Q;h)$ be~\eqref{eq:gen} with all $x_c=1$ and
$M(c,d)=h^{|[c,d]_Q|}$. The exponent contributed by an arc now counts
the colors in its closed interval. Use the following palettes.
\begin{align*}
 Q_6&=\{0,\ldots,5\},\quad
  \text{strict pairs }(0,1),(0,2),(3,1),(3,5),\\
 Q_4&=\{0,1,2,3\},\quad 0<1<2\text{ with }3\text{ isolated}.
\end{align*}
For instance, the color pairs $(0,1)$ and $(0,2)$ in $Q_4$ both
pass the strict test, but their interval factors are $h^2$ and $h^3$.
A tie has interval factor $h$ and an incomparable pair has factor one. Write $[h^6]$ for
extraction of the coefficient of $h^6$. The table gives exact counts.
Neither main theorem depends on these calculations.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Digraph & Statistic & Value\\ \midrule
$H$ & $S_H(Q_6)$ & $1\,145\,371\,660\,095\,392\,312\,172\,922$\\
$H\op$ & $S_{H\op}(Q_6)$ & $1\,145\,371\,659\,936\,668\,135\,823\,432$\\
\addlinespace
$D_+$ & $[h^6] I_{D_+}(Q_4;h)$ & $2\,913\,788\,934$\\
$D_-$ & $[h^6] I_{D_-}(Q_4;h)$ & $2\,913\,788\,939$\\
\bottomrule
\end{tabular}
\end{center}

\deschead{How to reproduce the counts}
Begin with one factor $M(c,d)$ per arc. To eliminate a vertex, multiply
the current factors involving its color and sum over that color. Replace
those factors by the resulting table on the other colors. Repeat until
a single number remains. Taking $M(c,d)=\indic{c\nleq_Q d}$ gives the
first two rows, with difference $158\,724\,176\,349\,490$.

For the last two rows work modulo $h^7$, or evaluate at $h=B=2^{43}$.
Each coloring contributes one monomial, so every coefficient is at most
$4^{21}<B$. The coefficients are therefore the base-$B$ digits. For
each graph separately extract $\lfloor I_D(Q_4;B)/B^6\rfloor\bmod B$.
Subtracting the $D_-$ digit from the $D_+$ digit gives $-5$. By
Section~\ref{sec:one}, four colors are necessary.

\deschead{Further questions}
How small can a rigid graph as in Theorem~\ref{th:alt} be? In
Theorem~\ref{th:many}, how small can $c$ be if we ask for connectivity
at least $n-c$ and exponentially many orientations for every
sufficiently large $n$?
\end{document}